\documentclass[a4paper,notitlepage,twoside,reqno,11pt]{amsart}

\usepackage{anysize}
\marginsize{3.4cm}{3.4cm}{3cm}{3cm}

\usepackage{amsmath}
\usepackage{amsthm}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{color}
\usepackage{indentfirst}
\usepackage{graphicx}
\usepackage{bbding}

\usepackage[hypertexnames=false,bookmarksopen=true,linktocpage=true,
  pdfstartview={XYZ null null 1.25}]{hyperref}
\usepackage{autonum}

\begin{document}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem*{rmk}{Remark}

\renewcommand{\theequation}{\arabic{section}.\arabic{equation}}
\makeatletter
\@addtoreset{equation}{section}
\makeatother

\newcommand{\C}{\mathbb{C}}
\newcommand{\Chat}{\widehat{\mathbb{C}}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\author{Xiaole He}
\title[Polynomial determinants and the Brjuno condition]{Polynomial determinants and the Brjuno condition for rational maps}

\begin{abstract}
We give a capacity proof of the necessity of the Brjuno condition for the linearizability of irrationally indifferent periodic points of rational maps of degree at least two. A local linearization determines a nested sequence of bounded sets. We show that a large jump between consecutive continued-fraction denominators forces an increase in the logarithmic capacity of these sets. The main step is the construction of a space of almost invariant polynomial quadratic differentials whose dimension grows linearly with the denominator. A Vandermonde determinant converts the resulting area estimates into a bound for the Brjuno series.
\end{abstract}

\date{\today}

\maketitle

\section{Introduction}

\subsection{Main result and background}

A linearizable holomorphic germ can have any irrational rotation number, as the rigid rotations themselves illustrate. For rational maps of degree at least two, however, the existence of a local linearization imposes an arithmetic restriction on the rotation number. Let \(p_n/q_n\) be the continued-fraction convergents of an irrational number \(\theta\). The Brjuno condition is
\[
\sum_{n\geq1}\frac{\log q_{n+1}}{q_n}<\infty.
\]
It is equivalent to finiteness of the standard Brjuno function \(\mathcal B(\theta)\) \cite{Yoccoz1995}.

\begin{thm}\label{thm:main}
Let \(R\) be a rational map of degree at least two, and let \(z_0\) be a periodic point of exact period \(h\). Suppose that \(R^h\) is locally conformally conjugate at \(z_0\) to the rotation \(w\mapsto e^{2\pi i\theta}w\), where \(\theta\) is irrational. Then
\[
\sum_{n\geq1}\frac{\log q_{n+1}}{q_n}<\infty.
\]
\end{thm}

Early examples of non-linearizable germs are due to Cremer \cite{Cremer1928,Cremer1938}, whereas linearization was established under a Diophantine condition by Siegel \cite{Siegel1942} and under the Brjuno condition by Brjuno \cite{Brjuno1971,Brjuno1972}. For rational maps, Douady asked in 1987 whether the Brjuno condition is also necessary \cite[p.~162, Remarque~2]{Douady1987}. Yoccoz \cite{Yoccoz1995} settled the quadratic case by showing that \(e^{2\pi i\theta}z+z^2\) is not linearizable at the origin whenever \(\theta\) fails the Brjuno condition, thereby characterizing the multipliers for which every holomorphic germ is linearizable. Avila, Buff, and Chéritat constructed quadratic Siegel disks with smooth boundaries \cite{BuffCheritat2004}; Buff and Chéritat subsequently related their conformal radius to the Brjuno function \cite{BuffCheritat2006}. See \cite{Milnor2006} for general background.

Beyond the quadratic family, Geyer studied Siegel disks and Herman rings in the Arnold family \cite{Geyer2001}. For general polynomials, Buff, Chéritat, and Roesch reduced Brjuno optimality to bounded-type estimates involving all critical points \cite{BuffCheritatRoesch2026}. Dudko, Luo, and Zhang established multicritical pseudo-Siegel bounds under the Zakeri restriction; combined with that reduction, their Theorem~I proves optimality for all neutral polynomials \cite{DudkoLuoZhang2026}.

More recently, Geyer proved the necessity of the Brjuno condition for rational maps of degree at least two and for structurally finite transcendental entire functions \cite[Theorem~1]{Geyer2026Brjuno}. In the rational case, his argument combines almost invariant quadratic differentials with exterior mass estimates to compare the univalence radii of Taylor truncations of the linearizing map. We also use pushforwards of quadratic differentials, but work directly in a fixed linearizing coordinate and bound the logarithmic capacities of a nested sequence of entrance sets through polynomial spaces of dimension proportional to \(q_n\).

\subsection{Strategy of the proof}

If compact sets \(K_1\subset K_2\subset\cdots\) contain a common disk and lie in a fixed bounded disk, then their Chebyshev constants \(\tau_n\) form an increasing sequence bounded away from zero and infinity, so the total increase of \(\log\tau_n\) is finite.

To use this observation, fix a linearizing neighbourhood \(U\) and an increasing sequence of invariant neighbourhoods \(U_n\) exhausting \(U\). Let \(E_n\) consist of points outside \(\overline U\) that enter \(U_n\) within \(n\) iterates, and put \(K_n=\overline{E_n}\). Since \(d=(\deg R)^h\geq2\), the normalized first return map \(F\) has a finite pole outside \(\overline U\), which supplies a common interior disk for every \(K_n\). Writing \(\lambda=e^{2\pi i\theta}\), we show that for consecutive continued-fraction denominators \(q\) and \(Q\) with \(Q\geq q^4\),
\[
\frac{\log Q}{q}
\leq4(d-1)\log\frac{\tau_{2Q}}{\tau_{\lfloor\sqrt q\rfloor}}
+\frac C{\sqrt q}.
\]
After finitely many initial terms, alternate intervals \([\lfloor\sqrt q\rfloor,2Q]\) are disjoint, so the capacity increments are summable. The remaining terms satisfy \((\log Q)/q<4(\log q)/q\) and are also summable.

The estimate relies on the near return \(|\lambda^q-1|\leq2\pi/Q\), which allows us to construct quadratic differentials that change little under pushforward by \(F^q\). Because the preimages
\[
F^{-iq}(E_q),\qquad 0\leq i<\lfloor Q/q\rfloor,
\]
are pairwise disjoint subsets of \(E_Q\), area contraction forces any almost invariant differential to have small area integral on \(E_q\).

To obtain the factor \(1/q\), we work in the space of polynomials of degree less than \(m=4(d-1)q\). Each pushforward creates at most \(2d-2\) independent polar conditions, so \(q\) pushforwards impose at most \((2d-2)q\) conditions and leave a subspace of dimension at least \(m/2\). On this subspace we gain a factor of \(Q^{-1}\) in area, up to polynomial factors in \(q\), yielding \(Q^{-m/2}\) across these \(m/2\) dimensions. Since the Vandermonde determinant has total degree \(\binom m2\), taking logarithms and dividing by \(\binom m2\) gives
\[
\frac{(m/2)\log Q}{\binom m2}=\frac{\log Q}{m-1},
\]
which is comparable to the Brjuno summand \((\log Q)/q\).

\section{Entrance sets and capacity increments}
\label{sec:entrance}

\subsection{Normalization and entrance sets}

Passing to the first return map and applying a Möbius transformation, we may assume that the given point is fixed at infinity. Denote the resulting map by \(F\) and its degree by \(d\); thus \(d=(\deg R)^h\geq2\). Its local linearization gives
\[
F(\chi(w))=\chi(\lambda w),\qquad \lambda=e^{2\pi i\theta},
\]
with
\[
F(x)=\lambda^{-1}x+O(1),\qquad
\chi(w)=\frac1w+\sum_{k\geq0}a_kw^k.
\]
Replacing \(x\) by \(x-a_0\) fixes infinity and does not change the multiplier. We may therefore assume throughout that
\begin{equation}\label{eq:normalized-chi}
\chi(w)=\frac1w+\sum_{k\geq1}a_kw^k.
\end{equation}
The function \(\chi\) is univalent near the origin, with its only pole at \(w=0\).

Choose \(s>0\) so that \(\chi\) is univalent on a neighbourhood of \(\{|w|\leq2s\}\). Write
\[
U(r)=\chi(\{|w|<r\}),\qquad s_n=s(1-2^{-n})\quad(n\geq1),
\]
and define
\[
E_n=F^{-n}(U(s_n))\setminus\overline{U(s)},
\qquad K_n=\overline{E_n}.
\]
Thus \(E_n\) consists of points outside \(\overline{U(s)}\) that enter the smaller target \(U(s_n)\) within \(n\) iterates. The increase from \(s_n\) to \(s_{n+1}\) will provide definite neighbourhoods used to pass from area integrals to pointwise estimates.

For a measurable set \(A\), write
\[
I_A(v)=\int_A|v(x)|\,dA(x),\qquad I_n(v)=I_{E_n}(v).
\]
Constants \(c,C>0\) may change from line to line and depend only on \(F\) and \(s\). They are independent of \(n,q,Q,m,t\), and polynomial indices unless explicitly stated otherwise.

\begin{lem}\label{lem:entrance}
The sets \(E_n\) are open and bounded, and
\[
E_n\subset E_{n+1},\qquad F^{-j}(E_n)\subset E_{n+j}\quad(j\geq0).
\]
There is a fixed nondegenerate closed disk \(D_0\) and a fixed \(R_0>0\) such that
\[
D_0\subset E_n\subset D(0,R_0)
\]
for every \(n\). Moreover, there is \(C>0\) such that
\begin{equation}\label{eq:entrance-cushion}
D(x,e^{-Cn})\subset E_{n+1}\qquad(x\in K_n).
\end{equation}
In particular, \(K_Q\subset E_{Q+1}\) and
\begin{equation}\label{eq:closed-preimage}
(F^t)^{-1}K_Q\subset E_{2Q}\qquad(0\leq t<Q).
\end{equation}
\end{lem}

\begin{proof}
The dynamics in \(U(2s)\) is rotation in the coordinate \(w\), so
\[
F^{-n}(U(r))\cap U(2s)=U(r)\qquad(r<s).
\]
This proves openness and shows that every \(K_n\) lies in the fixed bounded complement of \(U(2s)\). Each \(U(s_n)\) is invariant under \(F\). Thus, if \(x\in E_n\), then
\[
F^{n+1}(x)\in U(s_n)\subset U(s_{n+1}),
\]
and consequently \(x\in E_{n+1}\). If \(F^j(x)\in E_n\), then \(x\notin\overline{U(s)}\), and
\[
F^{n+j}(x)\in U(s_n)\subset U(s_{n+j}),
\]
which proves the preimage inclusion.

Infinity has local degree one. Since \(d\geq2\), there is a finite pole of \(F\). It lies outside \(U(2s)\) and is an interior point of \(E_1\), so a fixed closed neighbourhood of it is contained in every \(E_n\).

To prove \eqref{eq:entrance-cushion}, consider the function \(\min(s,|\chi^{-1}(z)|)\) on \(U(2s)\), extended by \(s\) outside \(U(2s)\). It is Lipschitz with respect to the spherical metric, and hence
\[
\operatorname{dist}_\sigma
\bigl(\overline{U(s_n)},\Chat\setminus U(s_{n+1})\bigr)
\geq c(s_{n+1}-s_n)=cs2^{-n-1}.
\]
If \(x\in K_n\), then \(F^n(x)\in\overline{U(s_n)}\). Let \(M>1\) be a spherical Lipschitz constant for \(F\). A neighbourhood of \(x\) of radius comparable to \(2^{-n}M^{-n}\) is then mapped by \(F^n\) into \(U(s_{n+1})\). Because \(K_n\) lies at a fixed positive distance from \(\overline{U(s)}\), a smaller neighbourhood remains disjoint from \(\overline{U(s)}\). Forward invariance of \(U(s_{n+1})\) implies that its \((n+1)\)-st image also lies in \(U(s_{n+1})\). Since Euclidean and spherical distances are comparable on the fixed bounded region, this radius can be written as \(e^{-Cn}\). This proves \eqref{eq:entrance-cushion}, and \eqref{eq:closed-preimage} follows by applying \(F^{-t}\) to \(K_Q\subset E_{Q+1}\).
\end{proof}

\subsection{Chebyshev capacity and a coefficient estimate}

For compact \(K\subset\C\), define
\[
\tau(K)=\inf_{n\geq1}\ \inf_{\substack{P\text{ monic}\\\deg P=n}}
\|P\|_{\infty,K}^{1/n}.
\]
This is the Chebyshev constant, equivalently the logarithmic capacity in this setting \cite{Ransford1995}. Set \(\tau_n=\tau(K_n)\). Monotonicity under inclusion, Cauchy's estimate on a fixed inner disk, and the monomial \(x^n\) on a fixed outer disk give
\begin{equation}\label{eq:tau-bounds}
0<c\leq\tau_n\leq C<\infty.
\end{equation}

\begin{lem}\label{lem:chebyshev-coefficient}
Let \(\Omega_\infty\) be the component of \(\Chat\setminus K\) containing infinity. Suppose that \(g\) is holomorphic on \(\Omega_\infty\),
\[
\limsup_{x\to\partial\Omega_\infty}|g(x)|\leq M,
\qquad
g(x)=a x^{-j}+O(x^{-j-1})\quad(x\to\infty)
\]
for some \(j\geq1\). Then
\begin{equation}\label{eq:chebyshev-coefficient}
|a|\leq M\tau(K)^j.
\end{equation}
\end{lem}

\begin{proof}
For a monic polynomial \(P\) of degree \(n\), the function \(g^nP^j\) is holomorphic on \(\Omega_\infty\) with value \(a^n\) at infinity. By the maximum modulus principle on \(\Omega_\infty\),
\[
|a|^n\leq(M+\varepsilon)^n\|P\|_{\infty,K}^j
\]
for every \(\varepsilon>0\). Letting \(\varepsilon\to0\), taking \(n\)-th roots, and taking the infimum over \(P\) and \(n\) proves the inequality.
\end{proof}

\subsection{A determinant estimate}

\begin{lem}\label{lem:determinant-estimate}
Let \(K\) be nonempty and compact, let \(A\) be a bounded open set, and suppose that
\[
D(x,\rho)\subset A\qquad(x\in K).
\]
If \(f_1,\ldots,f_m\) are polynomials of degree less than \(m\), and \(V\) is their coefficient matrix in the power basis, then
\begin{equation}\label{eq:determinant-estimate}
|\det V|\,\tau(K)^{\binom m2}
\leq\frac{m!}{(\pi\rho^2)^m}\prod_{j=1}^m I_A(f_j).
\end{equation}
\end{lem}

\begin{proof}
Choose \(x_1\in K\) arbitrarily. After choosing \(x_1,\ldots,x_j\), choose \(x_{j+1}\in K\) maximizing \(|P_j|\), where \(P_j(x)=\prod_{i=1}^j(x-x_i)\). Since \(P_j\) is monic of degree \(j\),
\[
\prod_{i=1}^j|x_{j+1}-x_i|
=\|P_j\|_{\infty,K}\geq\tau(K)^j.
\]
Multiplying over \(1\leq j<m\), we obtain
\[
\prod_{1\leq i<j\leq m}|x_i-x_j|
\geq\tau(K)^{\binom m2}.
\]
The evaluation determinant factors as
\[
\det(f_j(x_i))=\det(x_i^{k-1})_{i,k}\,\det V,
\]
so its modulus is at least \(|\det V|\tau(K)^{\binom m2}\). On the other hand, the area mean-value property gives
\[
|f_j(x_i)|\leq\frac{I_A(f_j)}{\pi\rho^2}.
\]
Expanding the evaluation determinant over all permutations proves \eqref{eq:determinant-estimate}.
\end{proof}

\subsection{The polynomial estimate and the Brjuno series}

Let \(q=q_n\), \(Q=q_{n+1}\), and assume that \(q\) is sufficiently large and \(Q\geq q^4\). Put
\[
m=4(d-1)q,\qquad\tau=\tau_{2Q}.
\]

\begin{prop}\label{prop:polynomial-estimate}
There are polynomials \(f_1,\ldots,f_m\) of degree less than \(m\) with the following properties. Their coefficient matrix \(V\) in the power basis satisfies
\begin{equation}\label{eq:polynomial-determinant}
|\det V|=\tau^{-\binom m2},
\end{equation}
and their area integrals satisfy
\begin{equation}\label{eq:polynomial-area}
I_q(f_j)\leq
\begin{cases}
Cm^{7/2}/Q,&1\leq j\leq m/2,\\
Cm^{5/2},&m/2<j\leq m.
\end{cases}
\end{equation}
\end{prop}

The construction occupies Sections \ref{sec:pushforwards}--\ref{sec:almost-invariant}. We first show that it implies Theorem \ref{thm:main}. Let \(1\leq t<q\) be an integer. By \eqref{eq:entrance-cushion},
\[
D(x,e^{-Ct})\subset E_q\qquad(x\in K_t).
\]
Apply Lemma \ref{lem:determinant-estimate} with \(K=K_t\), \(A=E_q\), and \(\rho=e^{-Ct}\). Proposition \ref{prop:polynomial-estimate} gives
\[
\left(\frac{\tau_t}{\tau}\right)^{\binom m2}
\leq m!\bigl(Cm^3e^{Ct}\bigr)^mQ^{-m/2}.
\]
Here the two area exponents average to \((7/2+5/2)/2=3\).
Taking logarithms and rearranging yields
\[
\frac m2\log Q
\leq\binom m2\log\frac{\tau}{\tau_t}
+Cm(t+\log m).
\]
Since \(K_t\subset K_{2Q}\), the logarithmic ratio is nonnegative. Dividing by \(mq/2\) gives
\begin{equation}\label{eq:flexible-increment}
\frac{\log Q}{q}
\leq4(d-1)\log\frac{\tau_{2Q}}{\tau_t}
+C\frac{t+\log q}{q}.
\end{equation}
Choosing \(t=\lfloor\sqrt q\rfloor\) balances the error term \(t/q\) against the separation of alternate intervals \([\lfloor\sqrt q\rfloor,2Q]\), and yields
\begin{equation}\label{eq:sqrt-increment}
\frac{\log Q}{q}
\leq4(d-1)\log\frac{\tau_{2Q}}{\tau_{\lfloor\sqrt q\rfloor}}
+\frac C{\sqrt q}.
\end{equation}

\begin{proof}[Proof of Theorem \ref{thm:main}, assuming Proposition \ref{prop:polynomial-estimate}]
We restrict to sufficiently large \(q\). A pair \((q,Q)\) is retained if \(Q\geq q^4\).

For every sufficiently large unretained pair,
\[
\frac{\log Q}{q}<4\frac{\log q}{q}.
\]
Since \(q_{n+2}\geq2q_n\), both \(\sum_n\log q_n/q_n\) and \(\sum_nq_n^{-1/2}\) converge.

For retained pairs, consider \([\lfloor\sqrt q\rfloor,2Q]\). If \((q,Q),(q',Q'),(q'',Q'')\) are three consecutive retained pairs, then
\[
q''\geq Q'\geq(q')^4\geq Q^4.
\]
Hence \(\lfloor\sqrt{q''}\rfloor>2Q\) once \(Q\) is sufficiently large. Alternate retained pairs therefore have disjoint intervals. On each of the two parity families, monotonicity and \eqref{eq:tau-bounds} bound the total logarithmic capacity increase by a fixed constant. The estimate \eqref{eq:sqrt-increment} and summability of \(q^{-1/2}\) now bound the retained contribution to the Brjuno series. The unretained contribution is bounded by \(4\sum_n\log q_n/q_n\), and finitely many initial terms are irrelevant.
\end{proof}

\section{Pushforwards and area estimates}
\label{sec:pushforwards}

\subsection{Area contraction and time averaging}

Let \(\mathcal V_m=\C[x]_{<m}\), regarded as polynomial quadratic differentials \(v(x)\,dx^2\). For a rational map \(F\) fixing infinity, define at a finite regular value \(y\)
\[
(\mathcal Lv)(y)=(F_*v)(y)
=\sum_{F(x)=y}\frac{v(x)}{F'(x)^2}.
\]
The square in the denominator matches the planar area Jacobian:
\[
\begin{aligned}
I_A(\mathcal Lv)
&\leq\int_A\sum_{F(x)=y}\frac{|v(x)|}{|F'(x)|^2}\,dA(y)\\
&=\int_{F^{-1}(A)}|v(x)|\,dA(x)
=I_{F^{-1}A}(v).
\end{aligned}
\]
Critical values form a finite set and do not affect area integrals. Summing over branches also shows that \((F^i)_*=(F_*)^i\).

All integrals below are finite on bounded sets. For polynomial inputs this follows from area contraction and the boundedness of \(F^{-i}(A)\) when \(A\) is bounded. Lemma \ref{lem:finite-rank} shows that the defect terms have at most simple finite poles, which are area integrable.

Write
\[
G=F^q,\qquad L=\left\lfloor\frac Qq\right\rfloor .
\]

\begin{lem}\label{lem:time-average}
For every polynomial \(v\),
\begin{equation}\label{eq:time-average}
I_q(v)\leq L^{-1}I_Q(v)+I_Q((\mathcal L^q-I)v).
\end{equation}
\end{lem}

\begin{proof}
Let \(J_i=G^{-i}(E_q)\), \(0\leq i<L\). Lemma \ref{lem:entrance} gives \(J_i\subset E_{(i+1)q}\subset E_Q\). These sets are pairwise disjoint. Indeed, if \(x\in J_i\), then \(F^{(i+1)q}x\in U(s_q)\). For \(j>i\), forward invariance gives \(F^{jq}x\in U(s_q)\subset U(s)\), whereas membership in \(J_j\) would require \(F^{jq}x\in E_q\), disjoint from \(\overline{U(s)}\).

Put \(e=\mathcal L^qv-v\). For \(0\leq i<L-1\), we have \(G^{-1}(J_i)=J_{i+1}\), and area contraction gives
\[
I_{J_i}(v)
\leq I_{J_i}(\mathcal L^qv)+I_{J_i}(e)
\leq I_{J_{i+1}}(v)+I_{J_i}(e).
\]
Iterating this inequality and using disjointness, we obtain
\[
I_q(v)\leq I_{J_i}(v)+\sum_{j<i}I_{J_j}(e)
\leq I_{J_i}(v)+I_Q(e)\qquad(0\leq i<L).
\]
At least one of the \(L\) disjoint sets \(J_i\) has \(v\)-mass at most \(I_Q(v)/L\). Choosing such an index proves \eqref{eq:time-average}.
\end{proof}

\begin{rmk}
This estimate is closely related to Geyer's exterior mass estimate \cite[Lemma~4]{Geyer2026Brjuno}. Here the disjoint preimage sets allow a direct averaging argument.
\end{rmk}

\subsection{A residue formula for the pushforward}

For a polynomial \(v\), let \(\mathcal Tv=[\mathcal Lv]_+\) denote the polynomial part at infinity of its pushforward coefficient. Fix a finite regular value \(y\), and put
\[
A_y(x)=\frac1{F'(x)(F(x)-y)},\qquad
\omega_y(x)=v(x)A_y(x)\,dx.
\]
For rational functions of \(x\), we use \([x^k]\) to denote coefficient extraction in the Laurent expansion at infinity.
Let \(\mathcal C\) be the set of finite critical points of \(F\) with finite critical values. For \(c\in\mathcal C\), define
\[
\ell_c(v)=\operatorname{Res}_{x=c}\left(\frac{v(x)}{F'(x)}\,dx\right).
\]

\begin{lem}\label{lem:finite-rank}
For every polynomial \(v\),
\begin{equation}\label{eq:unified-residue}
(\mathcal Lv)(y)
=[x^{-1}]\bigl(v(x)A_y(x)\bigr)
+\sum_{c\in\mathcal C}\frac{\ell_c(v)}{y-F(c)}.
\end{equation}
Moreover,
\begin{equation}\label{eq:polynomial-part-residue}
(\mathcal Tv)(y)=[x^{-1}]\bigl(v(x)A_y(x)\bigr),
\end{equation}
and \(\deg\mathcal Tv\leq\deg v\). In particular, \(\mathcal T\) preserves \(\mathcal V_m\) for every \(m\), and
\begin{equation}\label{eq:finite-rank-defect}
(\mathcal L-\mathcal T)v
=\sum_{c\in\mathcal C}\frac{\ell_c(v)}{y-F(c)},
\qquad
\operatorname{rank}(\mathcal L-\mathcal T)\leq2d-2.
\end{equation}
All identities extend meromorphically in \(y\) from the regular values.
\end{lem}

\begin{proof}
At a point \(a\) with \(F(a)=y\), regularity gives
\[
F(x)-y=F'(a)(x-a)+O((x-a)^2),
\]
so \(\operatorname{Res}_{x=a}\omega_y=v(a)/F'(a)^2\). Summing over the fibre gives \((\mathcal Lv)(y)\).

At \(c\in\mathcal C\), let \(e\geq2\) be the local degree and write \(a=F(c)\). Then
\[
\frac1{F(x)-y}=\frac1{a-y}+O((x-c)^e),
\qquad
\frac{v(x)}{F'(x)}=O((x-c)^{1-e}).
\]
The error product is holomorphic, and hence
\[
\operatorname{Res}_{x=c}\omega_y
=\frac{\ell_c(v)}{a-y}
=-\frac{\ell_c(v)}{y-a}.
\]
At a finite pole of order \(e\), the factor \(1/F'\) vanishes to order \(e+1\), while \(1/(F-y)\) vanishes to order \(e\). Thus \(A_y\) has a zero there and contributes no residue. The residue theorem, applied to \(\omega_y\), now gives \eqref{eq:unified-residue}: the sum of all finite residues is the coefficient of \(x^{-1}\) at infinity.

To identify the polynomial part, expand at infinity:
\[
[x^{-1}]\bigl(v(x)A_y(x)\bigr)
=\sum_{k\geq0}y^k[x^{-1}]
\frac{v(x)}{F'(x)F(x)^{k+1}}.
\]
If \(\deg v=j\), the \(k\)-th coefficient function is \(O(x^{j-k-1}\)). Thus only \(k\leq j\) can contribute to the coefficient of \(x^{-1}\), so the result is a polynomial in \(y\) of degree at most \(j\). Since the critical-value sum in \eqref{eq:unified-residue} tends to zero as \(y\to\infty\), this proves \eqref{eq:polynomial-part-residue} and the degree bound; \eqref{eq:finite-rank-defect} follows by subtraction.

Finally, writing \(F=A/B\) in lowest terms, the finite critical points are zeros of \(A'B-AB'\), whose degree is at most \(2d-2\). Hence \(\#\mathcal C\leq2d-2\), which proves the rank bound.
\end{proof}
\subsection{The common kernel}

Define
\[
\mathcal K_q=
\left\{
v\in\mathcal V_m:
(\mathcal L-\mathcal T)\mathcal T^iv=0
\text{ for }0\leq i<q
\right\}.
\]
At each iteration, at most \(2d-2\) linear conditions eliminate the newly created poles. This is the reason for choosing \(m=2(2d-2)q\).

\begin{lem}\label{lem:common-kernel}
The subspace \(\mathcal K_q\) satisfies
\[
\dim\mathcal K_q\geq m-(2d-2)q=\frac m2,
\]
and
\begin{equation}\label{eq:common-kernel}
\mathcal L^iv=\mathcal T^iv
\qquad(0\leq i\leq q,\ v\in\mathcal K_q).
\end{equation}
\end{lem}

\begin{proof}
Each map \((\mathcal L-\mathcal T)\mathcal T^i\) has rank at most \(2d-2\), which gives the dimension bound. If \(v\in\mathcal K_q\) and \(\mathcal L^iv=\mathcal T^iv\) for some \(i<q\), then \((\mathcal L-\mathcal T)\mathcal T^iv=0\), and hence
\[
\mathcal L^{i+1}v=\mathcal L\mathcal T^iv=\mathcal T^{i+1}v.
\]
Induction proves \eqref{eq:common-kernel}.
\end{proof}

\section{Polynomial estimates from the linearizing coordinate}
\label{sec:polynomial-estimates}

Throughout this section, let \(q=q_n\) and \(Q=q_{n+1}\) be consecutive continued-fraction denominators. Assume that \(q\) is sufficiently large and that \(Q\geq q^4\). Set
\[
m=4(d-1)q,\qquad\tau=\tau_{2Q}.
\]
In particular, \(m+2\leq Q\) and \(Q\geq2q\).

\subsection{Frequency filtering}

\begin{lem}\label{lem:filter}
For every \(j\in\{-1,0,\ldots,m\}\), there are coefficients \(u_{jt}\), \(0\leq t<Q\), such that
\begin{equation}\label{eq:filter-identities}
\sum_{t=0}^{Q-1}u_{jt}\lambda^{kt}=\delta_{jk}
\qquad(-1\leq k\leq m),
\qquad
\sum_{t=0}^{Q-1}|u_{jt}|\leq2.
\end{equation}
Moreover,
\begin{equation}\label{eq:mu-close}
|\lambda^q-1|\leq\frac{2\pi}{Q}.
\end{equation}
\end{lem}

\begin{proof}
Write \(p/Q=p_{n+1}/q_{n+1}\) and \(Q_+=q_{n+2}\). The complete-quotient formula gives
\[
\left|\theta-\frac pQ\right|<\frac1{QQ_+},
\qquad\gcd(p,Q)=1.
\]
The analogous estimate at \(p_n/q_n\) proves \eqref{eq:mu-close}.

Set \(\omega=e^{2\pi i p/Q}\), and define
\[
V_{tk}=\lambda^{kt},\qquad W_{tk}=\omega^{kt},\qquad
B_{jt}=Q^{-1}\omega^{-jt}
\]
for \(0\leq t<Q\) and \(-1\leq j,k\leq m\). Since \(m+2\leq Q\), root-of-unity orthogonality gives \(BW=I\). Also,
\[
|\lambda^{kt}-\omega^{kt}|
\leq2\pi|k|t\left|\theta-\frac pQ\right|,
\]
so for \(k\neq0\),
\[
|(B(V-W))_{jk}|
\leq\pi|k|(Q-1)\left|\theta-\frac pQ\right|
\leq\frac{\pi|k|}{Q_+}.
\]
The entry for \(k=0\) vanishes. Taking maximum absolute row sums gives
\[
\|BV-I\|_\infty
\leq\frac{\pi\bigl(1+m(m+1)/2\bigr)}{Q_+}\leq\frac12
\]
for \(q\) sufficiently large. Thus \(\|(BV)^{-1}\|_\infty\leq2\). The rows of \((BV)^{-1}B\) provide the required coefficients: \((BV)^{-1}BV=I\), and the maximum absolute row sum of \(B\) is one.
\end{proof}

\begin{rmk}
Unlike the polynomial filter in \cite[Lemma~10]{Geyer2026Brjuno}, which preserves a prescribed frequency and annihilates the lower positive ones, the Fourier construction above separates all frequencies from \(-1\) to \(m\) simultaneously with uniformly bounded coefficient norms.
\end{rmk}

\subsection{Two applications of coefficient extraction}

For \(0\leq j<m\), define
\[
r_j(x)=[w^{j+1}]\frac1{\chi(w)-x}.
\]
Expansion in powers of \(x/\chi(w)\) shows that \(r_j\) is monic of degree \(j\). If \(h(\chi(w))=\sum_{k=-1}^{\infty}c_kw^k\), define
\[
\mathcal F_jh(x)=\sum_{t=0}^{Q-1}u_{jt}h(F^t(x)).
\]
The rotation conjugacy and \eqref{eq:filter-identities} give
\begin{equation}\label{eq:filtered-series}
(\mathcal F_jh)(\chi(w))=c_jw^j+O(w^{m+1}).
\end{equation}

\begin{lem}\label{lem:simultaneous}
For \(1\leq j\leq m\) and \(0\leq k<m\),
\begin{equation}\label{eq:simultaneous-estimates}
|a_j|\leq C\tau^j,
\qquad
I_Q(r_k)\leq C\tau^{k+1}.
\end{equation}
\end{lem}

\begin{proof}
First take \(h(x)=x\). For \(1\leq t<Q\), every finite pole of \(F^t\) outside \(\overline{U(s)}\) belongs to \(E_t\subset E_{2Q}\), whereas \(F^0\) has no finite pole; inside \(\overline{U(s)}\), the only pole is at infinity, and frequency \(-1\) is annihilated by the filter. If \(x\notin K_{2Q}\) is sufficiently close to \(\partial K_{2Q}\), then \(x\notin\overline{U(s)}\), so \(F^t(x)\notin U(s_1)\) for every \(0\leq t<Q\) (otherwise \(x\in E_t\subset E_{2Q}\) for \(t\geq1\), or \(x\in U(s_1)\subset\overline{U(s)}\) for \(t=0\)). Hence the points \(F^t(x)\), \(0\leq t<Q\), lie in a fixed bounded set, and Lemma \ref{lem:chebyshev-coefficient} applied to \(\mathcal F_jh\) on the component at infinity of \(\Chat\setminus K_{2Q}\) gives \(|a_j|\leq C\tau^j\).

Next, for measurable \(|\varphi|\leq1\) on \(E_Q\), define
\[
C_\varphi(z)=\int_{E_Q}\frac{\varphi(y)}{z-y}\,dA(y),
\qquad C_\varphi(\infty)=0.
\]
Splitting the integral into \(|z-y|<1\) and \(|z-y|\geq1\) gives a uniform bound in modulus on the whole sphere. The transform is holomorphic off \(K_Q\). By \eqref{eq:closed-preimage}, \(F^t(x)\notin K_Q\) for \(x\notin K_{2Q}\) and \(0\leq t<Q\), so for \(0\leq k<m\), \(\mathcal F_{k+1}C_\varphi\) is holomorphic and uniformly bounded on the component at infinity of \(\Chat\setminus K_{2Q}\).

The geometric expansion of \((\chi(v)-y)^{-1}\) converges uniformly for \(y\in E_Q\) and sufficiently small \(v\), so integration and coefficient extraction commute. Applying \(\mathcal F_{k+1}\), we find
\[
(\mathcal F_{k+1}C_\varphi)(\chi(w))
=w^{k+1}\int_{E_Q}\varphi(y)r_k(y)\,dA(y)+O(w^{k+2}).
\]
Lemma \ref{lem:chebyshev-coefficient} bounds the integral by \(C\tau^{k+1}\). Choosing \(\varphi=\overline{r_k}/|r_k|\) where \(r_k\neq0\), and zero elsewhere, proves the area estimate.
\end{proof}

\subsection{Transformation of the Cauchy kernel}

Define
\[
\mathsf R(w,x)=\frac1{\chi(w)-x}.
\]
Applying \eqref{eq:polynomial-part-residue} to the monomial \(x^j\) gives
\[
(\mathcal Tx^j)(y)=[x^{-1}]\bigl(x^jA_y(x)\bigr)
=[x^{-j-1}]A_y(x).
\]
Since \(A_y\) vanishes at infinity, its Laurent expansion is therefore
\begin{equation}\label{eq:A-y-coefficients}
A_y(x)=\sum_{j\geq0}\frac{(\mathcal Tx^j)(y)}{x^{j+1}}.
\end{equation}
On the other hand, expanding the Cauchy kernel as a geometric series,
\[
\mathsf R(w,x)=\sum_{j\geq0}\frac{x^j}{\chi(w)^{j+1}}.
\]
Because \(1/\chi(w)\) has a simple zero at the origin, each coefficient of \(w\) involves only finitely many values of \(j\). Applying \(\mathcal T\) coefficientwise and comparing the two expansions, we obtain
\begin{equation}\label{eq:transform-R}
\begin{aligned}
\mathcal T\mathsf R(w,y)
&=\sum_{j\geq0}\frac{(\mathcal Tx^j)(y)}{\chi(w)^{j+1}}
=A_y(\chi(w))\\
&=\frac1{F'(\chi(w))}\mathsf R(\lambda w,y).
\end{aligned}
\end{equation}
Differentiating \(F(\chi(w))=\chi(\lambda w)\) yields
\[
F'(\chi(w))\chi'(w)=\lambda\chi'(\lambda w).
\]
Thus, with \(H(w)=-w^2\chi'(w)\),
\begin{equation}\label{eq:one-step-R}
\mathcal T\mathsf R(w,y)
=\lambda\frac{H(w)}{H(\lambda w)}\mathsf R(\lambda w,y).
\end{equation}

\section{Almost invariant polynomial spaces}
\label{sec:almost-invariant}

The polynomials \(r_j\) have controlled area integrals. We now modify their generating function so that approximate invariance under \(\mathcal T^q\) follows from the same estimates.

\subsection{Iteration and the modified generating function}

Continue with the hypotheses and notation of Section \ref{sec:polynomial-estimates}, and put \(\mu=\lambda^q\). All generating-function identities below are understood modulo \(w^{m+1}\), with operators acting coefficientwise. Iterating \eqref{eq:one-step-R} makes all intermediate factors telescope:
\[
\mathcal T^q\mathsf R(w,y)
=\mu\frac{H(w)}{H(\mu w)}\mathsf R(\mu w,y).
\]
The preceding estimates control the coefficients of \(H\), but give no direct bounds for those of its reciprocal. We therefore multiply by \(H(\mu w)\) before extracting coefficients. This gives
\begin{equation}\label{eq:two-generating-identities}
\begin{aligned}
\mathsf V(w,x)&:=H(\mu w)\mathsf R(w,x),\\
\mathcal T^q\mathsf V(w,x)&=\mu H(w)\mathsf R(\mu w,x).
\end{aligned}
\end{equation}

For \(0\leq j<m\), define
\[
v_j(x)=[w^{j+1}]\mathsf V(w,x).
\]
Since \(H(0)=1\), each \(v_j\) is monic of degree \(j\). Taking coefficients in \eqref{eq:two-generating-identities} gives
\begin{equation}\label{eq:v-two-sums}
\begin{aligned}
v_j&=\sum_{k=0}^j\mu^kH_kr_{j-k},\\
\mathcal T^qv_j&=\sum_{k=0}^j\mu^{j+2-k}H_kr_{j-k},
\end{aligned}
\end{equation}
where \(H(w)=\sum_{k\geq0}H_kw^k\). Under the normalization \eqref{eq:normalized-chi}, the first terms are
\[
\begin{gathered}
r_0=1,\qquad r_1(x)=x,\qquad r_2(x)=x^2-a_1,\\
v_0=1,\qquad v_1(x)=x,\qquad v_2(x)=x^2-(1+\mu^2)a_1.
\end{gathered}
\]

\subsection{Proof of Proposition \ref{prop:polynomial-estimate}}

\begin{lem}\label{lem:v-area}
For \(0\leq j<m\),
\begin{equation}\label{eq:v-area}
I_Q(\tau^{-j}v_j)\leq C(j+1)^2,
\qquad
I_Q\bigl(\tau^{-j}(\mathcal T^q-I)v_j\bigr)
\leq\frac{C(j+1)^3}{Q}.
\end{equation}
\end{lem}

\begin{proof}
Direct expansion gives
\[
H_0=1,\qquad H_1=0,\qquad H_k=-(k-1)a_{k-1}\quad(k\geq2).
\]
Lemma \ref{lem:simultaneous}, \(|\mu|=1\), and the uniform upper bound for \(\tau\) give
\[
\tau^{-j}|H_k|I_Q(r_{j-k})
\leq C|H_k|\tau^{1-k}\leq C(k+1).
\]
The cases \(k=0,1\) use \(H_0=1\) and \(H_1=0\); the remaining cases use the displayed formula for \(H_k\). Summing over \(0\leq k\leq j\) establishes the first bound. Moreover,
\[
|\mu^{j+2-k}-\mu^k|
\leq(j+2)|\mu-1|
\leq\frac{2\pi(j+2)}Q.
\]
The same weighted sum therefore proves the second bound.
\end{proof}

Define an isomorphism \(\mathcal A:\C^m\to\mathcal V_m\) by
\[
\mathcal Az=\sum_{j=0}^{m-1}z_j\tau^{-j}v_j,
\]
and set \(Y=\mathcal A^{-1}(\mathcal K_q)\). By Lemma \ref{lem:common-kernel},
\[
\dim Y\geq\frac m2.
\]
Choose an orthonormal basis \(z^{(1)},\ldots,z^{(m)}\) of \(\C^m\) whose first \(m/2\) vectors belong to \(Y\), and define \(f_i=\mathcal Az^{(i)}\).

\begin{proof}[Proof of Proposition \ref{prop:polynomial-estimate}]
For a Euclidean unit vector \(z\), Lemma \ref{lem:v-area} and Cauchy--Schwarz give
\[
I_Q(\mathcal Az)
\leq C\sum_{j<m}|z_j|(j+1)^2
\leq C\left(\sum_{j<m}(j+1)^4\right)^{1/2}
\leq Cm^{5/2}.
\]
For \(1\leq i\leq m/2\), the polynomial \(f_i\) belongs to \(\mathcal K_q\), so \(\mathcal L^qf_i=\mathcal T^qf_i\) by Lemma \ref{lem:common-kernel}, and hence
\[
\begin{aligned}
I_Q((\mathcal L^q-I)f_i)
&=I_Q((\mathcal T^q-I)f_i)\\
&\leq\frac CQ\sum_{j<m}|z^{(i)}_j|(j+1)^3
\leq\frac{Cm^{7/2}}Q.
\end{aligned}
\]
Lemma \ref{lem:time-average}, \(L^{-1}\leq2q/Q\), and \(m=4(d-1)q\) therefore give
\[
I_q(f_i)\leq\frac{Cm^{7/2}}Q.
\]
For \(m/2<i\leq m\), since \(E_q\subset E_Q\), we have \(I_q(f_i)\leq I_Q(f_i)\leq Cm^{5/2}\). This proves \eqref{eq:polynomial-area}.

The power-basis matrix of \(\mathcal A\) is triangular with diagonal entries \(1,\tau^{-1},\ldots,\tau^{-(m-1)}\), because \(v_j\) is monic of degree \(j\). The matrix with columns \(z^{(i)}\) is unitary and has determinant of modulus one. Therefore the coefficient matrix \(V\) of \(f_1,\ldots,f_m\) satisfies
\[
|\det V|=\prod_{j=0}^{m-1}\tau^{-j}
=\tau^{-\binom m2}.
\]
This proves \eqref{eq:polynomial-determinant} and hence Proposition \ref{prop:polynomial-estimate}. Theorem \ref{thm:main} follows from the reduction in Section \ref{sec:entrance}.
\end{proof}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}